\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Weak two-colorings of triangulations of large edge-width},
 pdfsubject={Revised manuscript},pdfkeywords={triangulations, edge-width, weak coloring, perfect matchings}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathbb F_2}
\newcommand{\FF}{\mathbb K}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathcal H}
\newcommand{\one}{\mathbf 1}
\newcommand{\tr}{\mathsf T}
\newcommand{\st}{\operatorname{St}}
\newcommand{\ep}{\varepsilon}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\df}{def}
\title{\bfseries Weak two-colorings of triangulations\\of large edge-width}
\author{}
\date{}
\begin{document}
\maketitle
\vspace{-2.8em}
\begin{abstract}
We prove that on each fixed closed surface every triangulation of
sufficiently large edge-width admits a vertex two-coloring with no
monochromatic face. Equivalently, it contains a spanning bipartite
quadrangulation. This answers a question of K\"undgen and Ramamurthi.
In the cubic dual we seek a perfect matching whose complementary
two-factor is zero in binary homology. We distinguish two cases
according to whether, on a large subgraph, the homology class of
each closed walk determines the parity of its length. In the
first case we round a fractional matching using alternating face
boundaries. In the second we prove a simultaneous rank theorem for
inverses of signed skew adjacency matrices and apply it to an identity
among signed perfect-matching generating polynomials. The proof applies to both orientable and
nonorientable surfaces.


\end{abstract}

\section{Introduction}

A \emph{weak two-coloring} assigns one of two colors to each vertex of
an embedded graph so that each face sees both colors. The
\emph{edge-width} is the minimum length of a noncontractible cycle,
with value infinity if there is none. A surface here is compact,
connected and without boundary. Embeddings of triangulations and
quadrangulations are cellular, meaning that the faces are open disks.
We allow parallel edges. Facial triangles have three distinct vertices.
In a quadrangulation the facial closed walks have length four and
may repeat vertices or edges.

\begin{theorem}\label{main}
For every surface $\Sigma$ there is a constant $c(\Sigma)$ such that
every triangulation of $\Sigma$ of edge-width at least $c(\Sigma)$
admits a weak two-coloring.
\end{theorem}

This is Question 11.4 of K\"undgen and Ramamurthi~\cite{KR}, restated
as Question 1 by Noguchi~\cite{N} and by Enami~\cite{En}. For
\emph{even} triangulations, in which every vertex degree is even,
K\"undgen and Thomassen~\cite{KT} proved the large edge-width result on
the torus. Nakamoto, Noguchi and Ozeki~\cite{NNO} characterized the
even triangulations of the torus admitting a weak two-coloring and
proved the large edge-width result for even triangulations on general
surfaces. Noguchi~\cite{N} gave a characterization on the projective
plane without a degree restriction. Theorem~\ref{main} allows arbitrary
degrees on every surface. Our argument does not give a numerical value
of the threshold.

\subsection{The matching problem}

In a weak two-coloring each triangular face has exactly one monochromatic
edge. The corresponding dual edges form a perfect matching of the
cubic dual $H$. Deleting the monochromatic edges in the primal joins
triangles in pairs, giving a spanning bipartite quadrangulation.
Conversely, a spanning quadrangulation in the inherited embedding has
exactly two triangles in each of its faces, by counting in a
quadrangular disk with no interior vertices. A bipartition therefore
gives a weak two-coloring.

We recall the binary description of this observation. Write
$\HH=H_1(\Sigma;\F)$. In a cellularly embedded graph this is the
binary cycle space modulo the span of the facial boundaries. Edge
sets are added by symmetric difference. We write $[C]$ for the class
of an even subgraph $C$, or of the edges used oddly by a closed walk
$C$. For a perfect matching $M$ of a cubic graph $H$ put
\[
                     h(M)=[E(H)\setminus M]\in\HH .
\]
A sum of facial boundaries is precisely the set of edges separating
the two colors of a coloring of the faces. Since $E(H)\setminus M$
has degree two at every vertex, we obtain
\begin{equation}\label{target}
 \text{a weak two-coloring exists}
 \quad\Longleftrightarrow\quad h(M)=0
 \text{ for some perfect matching }M .
\end{equation}
We call a cubic embedding \emph{bad} if it has no such matching.

The matching problem suggests a character sum. On the torus, write
$h(M)=(a,b)$ in a binary basis. The four signs
$1,(-1)^a,(-1)^b,(-1)^{a+b}$ sum to four for the desired matchings
and to zero for all others. In general we use the signs
$(-1)^{\tau(h(M))}$ for $\tau$ in the binary dual $\HH^*$ of $\HH$.
We will give each edge its own variable, so that this cancellation
takes place separately for each matching.

\subsection{Strategy}

Assume that bad embeddings of arbitrarily large width exist.
Section~\ref{reduction} chooses minimal ones and shows that deleting
boundedly many edges leaves a component containing all but boundedly
many vertices. A matching lattice theorem supplies two kinds of
starting matching needed later.

The central distinction is whether, after such a deletion, some
$\tau\in\HH^*$ satisfies
\[
                 |W|\equiv\tau([W])\pmod 2
\]
for every closed walk $W$ in the large component. In this case every
facial walk there has even length. Section~\ref{round} uses alternating
signs around those faces to round a fractional matching in a prescribed
class. A short dual cycle bounds a disk, which is the key to controlling
both the size of a perturbation and the rounding of ties.

In the other case we remove a segment of an alternating cycle.
Each edge reaching the segment gives a column of a matrix obtained
from the inverse of a generic skew adjacency matrix. A character
changes signs in this matrix, giving what we call a \emph{twist}.
Section~\ref{single} relates the ranks for one twist to vertex
separators. Section~\ref{joint} shows that the ranks on a vertex and
its neighbors add across distinct twists, with boundedly many
exceptions. The proof differentiates a putative dependence at several
distant vertices. If ranks fail to add, a ratio of two twists must
measure length parity, returning us to the case already excluded.
Finally, Section~\ref{finish} shows that the absence of a matching
with $h(M)=0$ forces precisely a dependence forbidden by this rank
theorem. No Pfaffian orientation is required.

\section{Minimal counterexamples}\label{reduction}

For an embedded graph $H$, let $\rho(H)$ be the minimum number of
crossings with $H$ of a noncontractible simple closed curve avoiding
vertices and meeting edges transversely. For a cellular embedding this
is the edge-width of its dual. Indeed, a transverse curve gives a
homotopic dual walk. Splitting a noncontractible closed walk at a
repeated vertex leaves at least one noncontractible closed walk, and a
simple dual cycle can be drawn transversely. We count dual loops and
cycles of length two.

The dual of a triangulation is connected, cubic and bridgeless. A cut
in the dual gives an even subgraph in the primal, which has no loops.
In a bridgeless cubic graph the constant edge vector $1/3$ belongs to
the perfect matching polytope by Edmonds' theorem~\cite{Ed}. The vertex
sums are one and each odd cut has at least three edges. On the sphere
every even subgraph is a binary boundary, so any perfect matching
suffices. Fix a nonspherical $\Sigma$ for the rest of the paper.

\subsection{Deletion and replacement in disks}

\begin{lemma}\label{deletion}
Let $H$ be cellular and let $D\subseteq E(H)$ have $|D|<\rho(H)$.
Exactly one component $K$ of $H-D$ is cellular. Every other component
lies in a disk face of $K$, and
$\rho(K)\ge\rho(H)-|D|$. In particular the classes of simple cycles in $K$ span $\HH$.
\end{lemma}
\begin{proof}
Consider the spanning subgraph of the dual with edge set $D^*$.
Every simple cycle in it is contractible, so every closed walk in
any one component is contractible in $\Sigma$. Thicken this dual
subgraph to a small closed regular neighborhood $N$, using disks at
vertices and strips along edges. Each component of $N$ lies in a
disk. Indeed, each of its boundary circles is contractible and has a
unique disk side. If the component lay outside all those disks,
they would cap it to give $\Sigma$. Every loop on $\Sigma$ could then
be moved into the component, contradicting contractibility of all
loops there.

Fill the holes of these neighborhoods and retain the outermost
disks. The part of $\Sigma$ outside their interiors is connected.
The complement of the interior of $N$ is a regular neighborhood of
$H-D$, as one sees by assigning the strip at each primal-dual crossing
to the edge retained there. The component on the outside of the
outermost disks therefore thickens a single component $K$ of $H-D$,
with one complementary disk at each boundary circle. This proves
cellularity and locates the other components. The binary description
of homology for the cellular embedding of $K$ gives the last assertion.

Draw a shortest noncontractible dual cycle for $K$. It visits each
open face at most once. Within each visited face reroute the arc in
a narrow collar of one of the two boundary intervals between its
ends. Use the boundary of a regular neighborhood to distinguish
repeated occurrences. The collar avoids detached components and
meets the omitted edges only near their ends at $K$. Choose the
interval containing fewer such ends, counted with multiplicity.
The total extra cost is at most half the number of omitted ends at
$K$, hence at most $|D|$. The rerouting preserves the homotopy class.
\end{proof}

We will also use the converse observation that a connected embedding
of positive $\rho$ is cellular. Its regular neighborhood has only
contractible boundary circles and cannot lie in a disk, so capping
as above proves the assertion.

Suppose the boundary of a closed disk crosses the graph transversely
at $k$ points in edge interiors, called \emph{contacts}. In the disk make these points
private leaves, one per contact. Two gaps between consecutive contacts
divide the leaves into two intervals. The least number of crossings
of a disk arc between the gaps equals the minimum size of an edge
cut separating the two intervals, allowing cuts of leaf edges.

To see this, an arc separates the disk into two sides and pays for
each edge with ends on opposite sides. Conversely, label the vertices
by their sides in a minimum cut. Extend the labels along the boundary
with a single change in each prescribed gap and along each edge with
one change exactly when its ends differ. In each remaining region
join the changes in pairs by disjoint arcs, using a subdivision into
disks if needed. Equivalently one may interpolate the labels $-1,1$
on a triangulation respecting the embedded graph and take the zero
set. There is one arc between the prescribed boundary changes, along
with possible closed curves. Its crossing cost is at most the cut
size. If both ends are in one gap, an arc of cost zero suffices.

Consequently, replacing a disk by another disk with the same ordered
contacts and these same minimum cuts cannot decrease $\rho$. Put a transverse curve in general position
with respect to the disk boundary, avoiding the contacts. Restore
each passage of a new curve by an old arc of at most the same cost.
The resulting curve has the same homotopy class. If restored arcs
cross one another, splitting at the crossings retains an essential
simple curve at no greater cost. Also, whenever a new matching extends
unchanged outside the disk and with the same subset of contacts, the two complementary
two-factors have the same homology class. Their difference is a
binary cycle in a disk.

\subsection{Small cuts}

Suppose Theorem~\ref{main} fails. By \eqref{target} there are bad
bridgeless cubic embeddings with $\rho$ arbitrarily large. We first
eliminate two-edge cuts, starting with $\rho>2$. Both shores of a minimum cut are connected.
By Lemma~\ref{deletion}, one shore lies in a disk face of the other.
A thin neighborhood of this shore with its holes filled crosses just
the cut. Replace it by a single edge joining its two outside
attachments. These are distinct, since otherwise the third edge at
their common vertex would be a bridge. The result is bridgeless
because cycles through the cut used both cut edges. The minimum cut
between the two contacts remains one.

Both matching states of the new edge extend, using both contacts or
neither. Indeed every perfect
matching crosses the old cut in zero or two edges, and their average
number in a convex decomposition of the uniform vector is $2/3$.
The preceding disk argument preserves badness and the width bound.
Repeating gives bad 3-edge-connected cubic embeddings.

For each sufficiently large integer $n$ choose a bad 3-edge-connected cubic
cellular embedding $H=H_n$ on $\Sigma$ with $\rho(H)\ge n$ having as
few vertices as possible among such embeddings. Its order tends to
infinity, since the dual has a noncontractible cycle of length at most
the number of edges of $H$. Eventually $H$ is simple, as a loop or a parallel
pair would yield a cut of size at most two in a cubic graph of order
greater than two. Write $\delta_H(S)$ for the edges with just one
end in $S$. A cut is nontrivial if neither shore is a singleton.

\begin{lemma}\label{small}
For all sufficiently large $n$, $H$ has no nontrivial three-edge
cut. For each fixed $k$ there is a bound $g(k)$ on $|S|$ whenever
$|\delta_H(S)|\le k$ and the embedded induced subgraph $H[S]$ is
connected and lies in a disk.
\end{lemma}
\begin{proof}
For a nontrivial three-edge cut, replace the disk shore by a single
vertex with its three incident edges. Each nonconstant partition of
the three contacts still has minimum cut one. A cut of size below
three would lift by placing the old shore on the side of the new
vertex. Each perfect matching in a decomposition of the uniform
vector crosses the old odd cut exactly once, since the average is one.
Each individual cut edge occurs in some matching in the decomposition.
Thus every matching of the replacement extends. This contradicts
minimality.

For the second assertion assume $n>k$. Delete $\delta_H(S)$.
The connected graph $H[S]$ lies in a disk face of the cellular
component by Lemma~\ref{deletion}. Fill the holes of a thin neighborhood
of $H[S]$ within this face. The resulting disk crosses at most $k$
edges. Its interior graph is connected, since the parts in the filled
holes are attached to $H[S]$.

Record the cyclically ordered contacts and the subsets of leaf edges
that occur in matchings covering all interior vertices. Record one
more table. For each binary labeling of the leaves and each nonempty
$B\subseteq\{0,1\}$, minimize the number of edges with differently
labeled ends over extensions using exactly the labels in $B$ on the
interior vertices. Truncate the answer at $\max\{k,3\}$, including
infeasible cases. There are finitely many such records.

Replace the disk by a smallest connected disk drawing with this
record and at least one interior vertex. Require all interior degrees
to be three counting leaf edges, with just the prescribed leaves on
the boundary. Suppress the degree-two contact points on gluing.
Minimizing the table over $B$ recovers all ordinary leaf cut values,
since cutting leaf edges costs at most $k$. For any cut of size
below three in the new graph use the labels of the exterior endpoints
on the leaves and the actual set $B$ of interior labels. The table
restores a cut of at most that size in the old graph, with both
shores still nonempty. Thus 3-edge-connectivity is preserved, as are
the width bound and badness. Minimality bounds the old interior order
by the maximum of the representative orders. Take $g$ nondecreasing.
\end{proof}

\paragraph{Sequence convention.}
A bound is uniform in $n$ and may depend on $\Sigma$ and integers
fixed in advance. We freely pass to subsequences. After any bounded
number of edge or vertex deletions, the cellular component contains
all but boundedly many vertices. Indeed, delete incident edges to
handle a vertex deletion. Each other component has bounded boundary
in $H$ and its induced graph in $H$ still lies in a disk face of the
cellular component. Apply Lemma~\ref{small} to the bounded number
of such components. We call the cellular component the \emph{large
component}. Further bounded deletions leave the new large component
inside the old one.

\begin{lemma}\label{classes}
For every $\tau\in\HH^*$ some perfect matching $M$ satisfies
$\tau(h(M))=0$. At least two distinct values of $h$ occur.
\end{lemma}
\begin{proof}
The uniform vector shows that $H$ is matching-covered, meaning that
each edge belongs to a perfect matching. Every cut crossed exactly
once by every perfect matching has size three by evaluating the
uniform vector. Thus there is no nontrivial tight cut. In particular
the tight-cut decomposition has no Petersen brick, since the sole
factor $H$ is simple and has more than ten vertices.

The matching lattice theorem of Lov\'asz~\cite{Lov}
(see also \cite[Theorem 1.1]{AS}) now says that every integral vector
in the linear span of the perfect matching polytope is an integral
combination of perfect matching vectors. Apply this to three times
the uniform vector to get
$\one_{E(H)}=\sum_j a_j\one_{M_j}$ with $a_j\in\Z$. Summing at a
vertex gives $\sum_j a_j=3$. The same combination of complementary
two-factors is $2\one_{E(H)}$. Hence $\sum_j a_j h(M_j)=0$ in $\HH$.
Applying $\tau$ shows that the values $\tau(h(M_j))$ cannot all be
one. If the $h(M_j)$ were all equal, their common value would be
zero, contrary to badness.
\end{proof}

\section{When homology determines length parity}\label{round}

\begin{proposition}\label{parity}
There is no subsequence on which, after boundedly many edge deletions,
some $\tau\in\HH^*$ satisfies $|W|\equiv\tau([W])\pmod 2$ for every
closed walk $W$ of the large component.
\end{proposition}

Suppose otherwise. Choose $M$ by Lemma~\ref{classes} with
$\tau(h(M))=0$. For each deleted edge belonging to $M$, remove both
its endpoints as well. The new large component $K$ still satisfies
the parity condition. The surviving edges of $M$ cover every remaining
vertex and cannot join distinct components. Thus the restriction
$M_0$ to $K$ is a perfect matching. Every perfect matching of $K$ extends by keeping
$M$ elsewhere. The number
\[
     D=\sum_{v\in V(K)}(3-\deg_K v)
\]
is bounded, and $\rho(K)$ tends to infinity by Lemma~\ref{deletion}.

We will realize any $\eta\in\ker\tau$ as $[N\triangle M_0]$ for a
perfect matching $N$ of $K$. Taking $\eta=h(M)$ will give the desired
contradiction. The plan is to find a fractional matching with room
for a small perturbation, move it to the required class modulo real
face boundaries, and then round the face coefficients.

\subsection{Room for a perturbation}

\begin{lemma}\label{room}
There is a nonnegative vector $x_0$ on $E(K)$ with incident sum one
at every vertex, and a set $F$ of boundedly many edges, such that
\[
  \ep\le x_0(e)\le 1-\ep\quad(e\notin F),\qquad \ep=1/(3+D).
\]
\end{lemma}
\begin{proof}
Write $\df(S)=\sum_{v\in S}(3-\deg_K v)$. For an independent set $I$
put $J=N_K(I)$, $U=I\cup J$ and $b=|J|-|I|$. We have $b\ge0$ by
$M_0$. Subtracting the degree sum on $I$ from the sum on $J$ gives
\begin{equation}\label{deficit}
 |\delta_K(U)|+2|E(K[J])|
        =3b+\df(I)-\df(J)\le 3b+D .
\end{equation}
Call $I$ tight if $b=0$. Mark every edge in $\delta_K(U)$ or $E(K[J])$
for any tight $I$.

We first construct a fractional matching giving every unmarked edge
weight at least $\ep$. In units of $\ep$, reserve one unit on each
unmarked edge and let $r(v)$ be $3+D$ minus the number of units
reserved at $v$. We claim $r(I)\le r(J)$ for all independent $I$,
where $r$ is summed over a set. The difference between the reserved
degrees at $J$ and $I$ is zero for tight $I$. Otherwise it is at most
$3b+D\le(3+D)b$ by \eqref{deficit}. This proves the claim.

In fact $r(S)\le r(N_K(S))$ for every $S$, with the open neighborhood
defined as the union of the vertex neighborhoods. Apply the claim to
$I=S\setminus N_K(S)$ and use $N_K(I)\subseteq N_K(S)\setminus S$.
Take a left and a right copy of each vertex $v$, with $r(v)$ clones
of each copy. Join all left clones of $u$ to all right clones of $v$
whenever $uv\in E(K)$. The inequalities just proved give Hall's
condition by taking $S$ to be the set of vertices represented in any
set of left clones. A perfect matching in this bipartite graph sends
$r(v)$ units out of $v$ and brings $r(v)$ units into $v$. Average
the two directed amounts on each edge, add the reserved units, and
multiply by $\ep$ to obtain $x_0$.

We next locate the marked edges. For a tight $I$ take the bipartite
graph on $I,J$ consisting only of the edges between these sets.
The matching $M_0$ matches each of its components internally, since
all vertices of $J$ are needed for $I$. Each component therefore
gives a tight set and its full neighborhood. Each edge marked by $I$
is marked by at least one such component, including an edge joining
the $J$-parts of different components. Hence we may assume this
bipartite graph is connected.

Delete $\delta_K(U)$ and $E(K[J])$, at most $D$ edges in total.
The bipartite graph on $U$ is now a component. If it is small and
marks an edge, it has bounded order and contains a vertex with positive
deficit by \eqref{deficit}. If it is the large component, its cycle classes
span $\HH$ and have even length. Thus $\tau=0$, so all
closed walks in $K$ are even. The graph $K$ is bipartite and
connectedness of the graph between $I$ and $J$ puts $J$ in one
color class. In particular $E(K[J])$ is empty.

In this last case each component $W$ of $K-U$ has bounded order
and is matched internally by $M_0$. Its two color classes have equal
size. All edges of its nonempty boundary have their $W$ ends in the
color class of $I$, since the ends in $U$ lie in $J$. Subtracting
the two degree sums shows that the deficit in the other class exceeds
the deficit in this class by $|\delta_K(W)|$. Hence $W$ contains a
vertex of positive deficit.

Every marked edge is consequently within bounded distance of one of
at most $D$ deficient vertices. There are boundedly many marked edges.
Take $F$ to consist of them, all edges sharing an endpoint with them,
and all edges at deficient vertices. Outside $F$ the incident sum
condition and the lower bounds on the other edges give the upper
bound as well.
\end{proof}

\subsection{Alternating signs on walks and faces}

Let $A$ be the unsigned vertex-edge incidence matrix of $K$. A vector
$z$ with $Az=0$ will be called a circulation in this section. Each
face has an even boundary walk by the parity condition. Give the
successive edge occurrences on that walk alternating signs, starting
with either sign. The signed sum of their unit vectors is the column
for that face of an edge-face matrix $B$. Thus $AB=0$, since the
two occurrences at each corner have opposite signs. With a repeated
edge we count both occurrences. Modulo two, $B$ is the ordinary
facial boundary matrix.

Two elementary observations replace any need to orient the surface.
First, each $\eta\in\ker\tau$ has an integral circulation $z_0$ whose
reduction modulo two represents $\eta$. Take a closed walk representing
$\eta$, joining the components of an even subgraph by paths traversed
out and back if necessary. Its length is even. Give its successive
steps alternating signs and sum their signed edge vectors. This
gives $z_0$, and adding twice any integral circulation preserves its
binary class.

Our second observation uses the width to control vectors orthogonal
to all the alternating face boundaries.

\begin{lemma}\label{short}
If $B^\tr g=0$ for a real edge vector $g$ supported on fewer than
$\rho(K)$ edges, then $g\in\im A^\tr$.
\end{lemma}
\begin{proof}
If $g\ne0$, the dual edges of its support form a nonempty graph with
no vertex of degree one, by the face equations. It contains a simple
cycle, possibly a loop or a digon. Its length is below $\rho(K)$, so
draw it as a transverse simple curve bounding a disk. Each edge it
crosses is crossed exactly once and has its ends on opposite sides.
The graph induced by the vertices inside the disk lies in the disk.
It is bipartite, since its closed walks are contractible and hence
even. Give its two classes values $1,-1$ and all exterior vertices
value zero, forming a vector $p$. Then $A^\tr p$ is supported exactly
on the crossed edges, with values $\pm1$ there. Subtract a multiple
of $A^\tr p$ to kill one nonzero entry of $g$. This introduces no
new support and preserves $B^\tr g=0$. Induct on the support size.
\end{proof}

\subsection{The size of a homology class}

Let $C_{\Z}=\ker_{\Z}A$, $C_{\R}=\ker_{\R}A$, and write
\[
 V=C_{\R}/\im_{\R}B,\qquad \pi:C_{\R}\longrightarrow V,\qquad
 \Lambda=\pi(C_{\Z}).
\]
The lattice $\Lambda$ is discrete and spans $V$, since these spaces
and the quotient map admit rational bases and coordinates.
The dimension $d$ of $V$ is at most $2-\chi(\Sigma)$ by Euler's
formula. Indeed the columns of $A$ on a spanning tree are independent,
and the rows of $B$ on the edges of a dual spanning tree are independent
by the same leaf elimination. Thus the dimension is bounded throughout.

Let $F$ be as in Lemma~\ref{room}, and set $f=|F|$. A small perturbation
must vanish on $F$. The allowed directions in the quotient form the
centrally symmetric convex set
\[
 \mathcal U=\pi\{u\in C_{\R}:u|_F=0,\ \|u\|_\infty\le1\}.
\]
A functional on $V$ belongs to the dual lattice $\Lambda^*$ if it
takes integer values on $\Lambda$.

\begin{lemma}\label{width}
For each nonzero $\lambda\in\Lambda^*$,
\[
              \max_{v\in\mathcal U}\lambda(v)\ \ge\
                          (\rho(K)-f)/2 .
\]
\end{lemma}
\begin{proof}
The function $\lambda\pi$ on $C_{\Z}$ extends to an integral linear
functional $g$ on all edge vectors, since $\Z^{E(K)}/C_{\Z}$ is
isomorphic to the free abelian group $\im_{\Z}A$. Thus
$\lambda\pi(u)=g^\tr u$ on $C_{\R}$ and $B^\tr g=0$.
Linear programming duality gives
\begin{equation}\label{dual}
 L:=\max_{v\in\mathcal U}\lambda(v)
   =\min_{p\in\R^{V(K)}}\sum_{uv\in E(K)\setminus F}|g_{uv}+p_u+p_v|.
\end{equation}
Indeed the multipliers for $Au=0$ add $A^\tr p$ to the objective
coefficients, and maximizing independently on $[-1,1]$ on each free
edge gives the displayed sum.

We turn a minimizing potential $p$ into an integral one without
paying separately for rounding at each vertex. For a common uniform
$t\in(0,1)$ use
\[
                R_t(x)=\lfloor x+t\rfloor+\lceil x-t\rceil .
\]
This function is odd and nondecreasing, has mean $2x$, and satisfies
$R_t(x+j)=R_t(x)+2j$ for integers $j$. Since
\[
 2g_{uv}+R_t(p_u)+R_t(p_v)=R_t(g_{uv}+p_u)-R_t(-p_v),
\]
the right side has a fixed weak sign for all $t$. Its expected
absolute value is consequently $2|g_{uv}+p_u+p_v|$. Each nonzero
integer has absolute value at least one. Thus for some $t$ the vector
$2g+A^\tr R_t(p)$ has support of size at most $f+2L$.
It is killed by $B^\tr$ and induces $2\lambda$ on the quotient.
If $f+2L<\rho(K)$, Lemma~\ref{short} says it annihilates every
circulation, a contradiction.
\end{proof}

For large $n$, $\rho(K)>f$ and $\mathcal U$ spans $V$. Indeed its
span is rational, so a proper span would be annihilated by a nonzero
dual lattice vector. In positive dimension use $\mathcal U$ as the
unit ball of a norm. Lemma~\ref{width} bounds the shortest nonzero
dual norm from below. We record the elementary conversion to an
approximation bound.

\begin{lemma}\label{cover}
Let $\Gamma$ be a full lattice in a normed space of dimension $d>0$.
If the shortest nonzero dual lattice norm is $L$, every point is
within distance $(2^d-1)/(2L)$ of $\Gamma$.
\end{lemma}
\begin{proof}
Take a shortest nonzero dual vector $\lambda$. Then
$\lambda(\Gamma)=\Z$, as otherwise we could divide $\lambda$ by an
integer greater than one. Move the point until its $\lambda$-value
is a nearest integer, at cost at most $1/(2L)$ by moving along a unit
vector on which $\lambda$ attains $L$. Translate by a lattice vector
to land in $\ker\lambda$.

Every nonzero integral functional on the lattice in this hyperplane
extends to some $\nu\in\Gamma^*$, by adjoining a lattice vector of
$\lambda$-value one to a basis. The norm of the restriction is
$\inf_{t\in\R}\|\nu+t\lambda\|_*$ by the Hahn--Banach theorem.
If this were below $L/2$, rounding a suitable $t$ to a nearest
integer would give a nonzero dual vector shorter than $L$.
Thus the next shortest dual norm is at least $L/2$. Induction, with
zero cost in dimension zero, gives the bound
$1/(2L)+(2^{d-1}-1)/L$.
\end{proof}

\subsection{Rounding the faces}

\begin{proof}[Proof of Proposition~\ref{parity}]
Fix $\eta\in\ker\tau$ and its integral lift $z_0$ from above. In the
norm with unit ball $\mathcal U$, Lemmas~\ref{width} and~\ref{cover}
give covering radius at most
$2(2^d-1)/(\rho(K)-f)$ for $2\Lambda$. This tends to zero, whereas
$\ep$ is bounded away from zero. Since $x_0-\one_{M_0}$ is a
circulation, approximate $\pi(x_0-\one_{M_0})$ by a point of the
coset $\pi(z_0)+2\Lambda$ to within strictly less than $\ep$.
By the definition of $\mathcal U$ we can lift the correction to a
circulation $u$ with $u|_F=0$ and $\|u\|_\infty<\ep$. For $d=0$
take $u=0$. Equality in the quotient now means
\[
  x=x_0+u=\one_{M_0}+z'+Bp,\qquad
  z'\in z_0+2C_{\Z},
\]
where $p$ is a real vector indexed by the faces. The vector $x$
has incident sums one, lies in $[0,1]$ on every edge, and is strictly
between zero and one off $F$.

Round each face coefficient to a nearest integer to obtain $q$.
The two incidences at any edge change its coordinate by at most one
in total. If $0<x_e<1$, the new integral value must therefore be
zero or one. If $x_e$ is integral, the two signed face coefficients
sum to an integer. Their rounding errors cancel unless both are
half-integers. We choose those ties consistently as follows.

Give each dual edge the sign $-ab$, where $a,b\in\{1,-1\}$ are
the two separate incidence signs in $B$, even for a dual loop.
Call a dual edge constrained if $x_e$ is integral and both incident
coefficients are half-integers. The rounding errors at its ends
must then differ by the multiplier $-ab$ to cancel on $e$. The product around a dual face at $v$ is
one, because the $\deg_K v$ pairs of corner signs are opposite and
cancel the $\deg_K v$ minus signs. Thus the product around the
boundary of a disk is one by multiplying the facial equations inside.
All constrained dual edges lie in $F^*$, so every simple cycle
of constrained edges bounds a disk by $|F|<\rho(K)$. Choose one
rounding error $\pm1/2$ in each connected component of the constraints
and propagate it along a spanning tree. The cycle products guarantee
consistency on the remaining edges, even for two incidences of the
same face. Unconstrained ties may be resolved arbitrarily.

Now $\one_{M_0}+z'+Bq$ is binary with incident sums one, since
$Az'=0$ and $AB=0$. It gives a perfect matching $N$ of $K$. Modulo two
the vector $Bq$ is a sum of facial boundaries, so
$[N\triangle M_0]=\eta$. Take $\eta=h(M)$ and extend $N$ by $M$ elsewhere.
The complementary two-factor changes class by $h(M)$ and hence has
class zero, contrary to badness.
\end{proof}

\section{Ranks for one skew adjacency matrix}\label{single}

By Proposition~\ref{parity}, after any bounded deletions the large
component cannot be bipartite along a subsequence. This is the case
$\tau=0$ of the proposition. We use precisely this consequence here.
The full proposition will enter in Section~\ref{joint}.

Let $R$ be obtained from $H$ by boundedly many vertex and edge
deletions, and suppose $R$ has a perfect matching. We use $R$ for
its vertex set in matrix indices. Adjoin a bounded set $Y$ of private
leaves, called \emph{inputs}, and let $A_Y\subseteq R$ be the set of
their neighbors. Several inputs may have the same neighbor. Later
they will represent edges to a deleted path. We also use artificial
inputs to select columns of an inverse.

Choose an orientation of $R$ and give every edge $e$ an independent
indeterminate $x_e$. The skew adjacency matrix $K$ has entry $x_e$
in the forward direction of $e$, entry $-x_e$ in the reverse
direction, and zeros elsewhere. From here on $K$ denotes a matrix.
Let $L$ be the block of rows $R$ and columns $Y$, each column with
one nonzero entry at its neighbor, either a signed leaf variable or
a nonzero constant. We work over the rational function field $\FF$
over $\mathbb Q$ in all the variables, including any auxiliary edge variables used
later. Recall that the Pfaffian of a skew matrix of even order is
a signed sum over pairings of its indices. For each pairing the term
is the product of the corresponding entries, with sign given by the
permutation listing the pairs in order. Here the nonzero terms
correspond to perfect matchings of $R$, and distinct matchings give
distinct monomials. Thus $\Pf(K)\ne0$ and $\det K=\Pf(K)^2\ne0$.
Put
\[
 G=K^{-1},\qquad b=-GL,\qquad d(X)=\rk b[X,Y]\quad (X\subseteq R).
\]
Thus each input gives a scaled inverse column. Write $b(v)$ for the
row at $v$ and $\st(v)=\{v\}\cup N_R(v)$ for its closed star. At a
vertex of degree three outside $A_Y$ the equation $Kb=-L$ gives
\begin{equation}\label{harm}
                   \sum_{u\sim v}K(v,u)b(u)=0 .
\end{equation}
The four star rows have rank at most three. When equality holds,
the center and any two neighbors are independent, since
\eqref{harm} is then the only relation up to scale and all three
coefficients are nonzero. This observation also holds in a quotient.

\subsection{A separator formula}

\begin{lemma}\label{separator}
For $X\subseteq R$,
\[
 d(X)=\min_{Z\subseteq R}\bigl(|Z|-q_X(Z)\bigr),
\]
where no component of $R-Z$ may meet both $X$ and $A_Y$, and
$q_X(Z)$ counts the odd components of $R-Z$ disjoint from
$X\cup A_Y$. In particular $Z$ must contain $X\cap A_Y$.
\end{lemma}
\begin{proof}
Put $A=A_Y$. The columns of $b$ are nonzero multiples of the
columns of $G$ indexed by $A$, possibly with repetitions. Hence
$d(X)=\rk G[X,A]$. The complementary matrix
$J=K[R\setminus A,R\setminus X]$ has the same nullity as $G[X,A]$.
Indeed $G$ maps vectors supported on $A$ whose images vanish on
$X$ bijectively onto vectors supported on $R\setminus X$ whose
images under $K$ vanish off $A$. Thus
\begin{equation}\label{nullity}
           d(X)=|X|+|A|-|R|+\rk J .
\end{equation}

Use the path-matching formula of Frank and Szeg\H{o}~\cite[Theorem
2.2]{FS} on $R-(X\cap A)$ with terminal sets $X\setminus A$ and
$A\setminus X$, and internal set $P=R\setminus(X\cup A)$. Discard
edges within each terminal set. They do not occur in $J$, and
restoring them can only join components already meeting the same
terminal set, preserving separation and the odd-component count.

For clarity we give the rank interpretation of the formula. A
path-matching consists of vertex-disjoint paths directed from the row
set $R\setminus A$ to the column set $R\setminus X$, with internal
vertices in $P$. Its value counts edges, counting a component consisting
of one edge with both ends in $P$ twice. In a minor expansion direct
each entry from row to column. The components are paths and cycles.
Terms with odd cycles cancel in pairs by reversing the first such
cycle in a fixed order of undirected cycles. An even cycle can be replaced by alternate
edges counted twice. Thus a nonzero minor yields a path-matching of
value at least its order. Conversely take a maximum path-matching,
use both directions of each isolated edge within $P$, and select
the rows of the tails and columns of the heads. The resulting
monomial cannot cancel. Its doubled edges are forced and each path
orientation is determined by its row-only and column-only endpoints of the selected minor.
This proves that $\rk J$ is the maximum value.

The cited formula gives this maximum as $|P|+\min(|Z'|-q)$, over
separators $Z'$ of the terminal sets, allowing deletions of terminals
and counting odd components missing both sets. Adjoining $X\cap A$
to $Z'$ gives exactly the separators $Z$ in our statement, with
$q=q_X(Z)$. Substitute in \eqref{nullity} and use
$|X|+|A|-|R|+|P|=|X\cap A|$.
\end{proof}

\subsection{The effect of a small rank}

For a fixed positive integer $a$ we use the following hypothesis,
denoted by $\mathcal R_a(Y)$. For every fixed $j$, eventually
\begin{equation}\label{reach}
           \rk b[R\setminus S,Y]\ge a
             \qquad\text{for every }S\subseteq R,\quad |S|\le j .
\end{equation}
We delete rows of the computed matrix $b$ and keep the inverse fixed.
The threshold for $n$ may depend on $j$. Equivalently, no subsequence
admits a bounded number of row deletions bringing the rank below $a$.

Fix $X\subseteq R$ and a minimizing $Z$ in Lemma~\ref{separator}. Call the odd components
counted by $q_X(Z)$ the \emph{islands}. Write $I$ for their union and
let $U$ be $Z$ together with all components of $R-Z$ missing $A_Y$.
In particular $X\subseteq U$. We count incidences in $R$ without
the input leaves. Put
\[
 \Delta(S)=\sum_{v\in S}(3-\deg_R v),\qquad
 \beta(Q)=|\delta_R(Q)|+\Delta(Q).
\]
The total $\Delta(R)$ is bounded. For an island $Q$,
$\beta(Q)=3|Q|-2|E(R[Q])|\ge|\delta_H(Q)|\ge3$.
Here $Q$ is proper since $R$ has a perfect matching and $Q$ is odd.
Write $e_R(S,T)$ for the number of edges between disjoint sets.
Counting the $3|Z|$ incidences available at $Z$ gives
\begin{equation}\label{count}
\begin{split}
 3d(X)+\Delta(I)={}&\Delta(Z)+2|E(R[Z])|\\
     &+ e_R(Z,R\setminus(Z\cup I))
                   +\sum_{Q\ \mathrm{island}}(\beta(Q)-3).
\end{split}
\end{equation}
Indeed every edge leaving an island in $R$ goes to $Z$, and
$d(X)=|Z|-q_X(Z)$. Each term on the right is nonnegative.

\begin{lemma}\label{smallU}
Suppose $\mathcal R_a(Y)$ holds. Whenever $d(X)\le a-2$, the set
$U$ defined above has bounded order, uniformly in $X$ and in the
minimizing separator.
\end{lemma}
\begin{proof}
By \eqref{count}, only boundedly many edges are internal to $Z$ or
join it to components other than islands. The nonsingleton islands
have bounded total boundary in $R$. Indeed, each has $\beta(Q)\ge5$
by odd order and Lemma~\ref{small}, with at most one exception if
its complement in $H$ is a singleton. The sum of the excesses over
three is bounded by \eqref{count}.

If $|U|$ is unbounded, pass to a subsequence where it tends to infinity.
Delete from $R$ the edges internal to $Z$, the edges from $Z$ to
nonislands and the edges from $Z$ to nonsingleton islands. This is
a bounded deletion separating $U$ from its complement. What remains
on $Z$ and the singleton islands is an isolated bipartite subgraph,
so it cannot contain the large component by Proposition~\ref{parity}.
Since the large component omits only boundedly many vertices, it
lies in $U$, hence is a component $Q_0$ of $R-Z$ missing $A_Y$.
The same separator $Z$ works for $X\cup Q_0$ and loses at most one
counted island. This gives $d(X\cup Q_0)\le a-1$ on a row set omitting
boundedly many vertices, contrary to $\mathcal R_a(Y)$.
\end{proof}

Call a fixed number of chosen vertices \emph{distant} if their
pairwise distances in $H$ tend to infinity along the sequence.
From an unbounded set of vertices we may, on a subsequence, choose
any fixed number of distant vertices, also at distances tending to
infinity from a prescribed bounded set. Indeed balls of any fixed
radius have bounded size, so we may greedily choose the vertices for
successively larger radii. We use this observation to obtain bounds
uniform over subspaces, which may themselves depend on the variables
and vary with $n$.

\begin{lemma}\label{one}
Let $s\ge0$ be a fixed integer and assume $\mathcal R_{3s+4}(Y)$. For every subspace
$D_0\subseteq\FF^Y$ of dimension at most $s$, the rows on $\st(v)$
have rank three in $\FF^Y/D_0$ at all but boundedly many vertices
$v$. The bound is uniform over $D_0$.
\end{lemma}
\begin{proof}
Suppose the conclusion fails. Choose $s+1$ distant vertices with
deficient star rank in the quotient, far from $A_Y$ and from all
vertices of degree below three in $R$. Let $X$ be the union of their
stars. By \eqref{harm}, each selected star has rank at most two in
the quotient. Therefore
\[
             d(X)\le 2(s+1)+s=3s+2 .
\]
By Lemma~\ref{smallU}, $U$ has bounded order. The $s+1$ stars belong
to distinct connected components of $R[U]$, since the stars are
connected and distant. Each component containing a chosen star is
free of degree deficits and input attachments.

For each component $U_j$ of $R[U]$, put $Z_j=Z\cap U_j$ and let
$q_j$ be the number of islands in $U_j$. Each island requires a
distinct vertex of $Z_j$ in the perfect matching of $R$, since it
is odd and all its neighbors outside it belong to $Z_j$. Thus
\[
 d(X)=\sum_j(|Z_j|-q_j),\qquad |Z_j|-q_j\ge0 .
\]
We claim that each component containing a chosen star contributes
at least three. Each of its islands uses at least three incidences
at $Z_j$ because the component has no deficits. At most
$3(|Z_j|-q_j)$ incidences remain. Every edge leaving $U_j$ starts
at $Z_j$. There are at least four such edges by Lemma~\ref{small},
since $U_j$ contains a star, has bounded order, and all its incident
edges in $H$ are present in $R$.

If a vertex of that star is outside $Z_j$, its component in $R-Z$
meets $X$ and hence is not an island. Its boundary uses at least
three more incidences at $Z_j$, disjoint from the four just counted.
If the entire star is inside $Z_j$, its three edges use six more
incidences there. Either way $3(|Z_j|-q_j)>6$, proving the claim.
It follows that $d(X)\ge3(s+1)$, a contradiction.
\end{proof}

\subsection{Columns at distant vertices}

\begin{lemma}\label{local}
Let $v_1,\ldots,v_k$ be distant vertices also far from $A_Y$, where
$k$ is fixed. For each $j$ let $z_j$ be a column supported on
$\st(v_j)$ with $z_j^\tr b\ne0$. The columns $Gz_1,\ldots,Gz_k$
remain independent after any bounded number of row deletions, in
the sense of \eqref{reach}.
\end{lemma}
\begin{proof}
Otherwise on a subsequence $f=\sum_j c_jGz_j$ has support of size
at most some constant $h$, with $c_j\ne0$ for at least one $j$.
Around this $v_j$, one of the $h+1$ pairs of distance layers
$(2,3),(4,5),\ldots,(2h+2,2h+3)$ misses the support. Write this pair
as $(r,r+1)$ and restrict $f$ to the ball of radius $r-1$, extending
by zero to obtain $f_j$. Since $K$ has entries only on edges,
$Kf_j$ is supported at distance at most $r$ and $K(f-f_j)$ at
distance at least $r+1$. Thus $Kf_j=c_jz_j$ by separation of the
sites. Since $f_j$ misses the input attachments, skew symmetry
gives the contradiction
\[
        0\ne c_jz_j^\tr b=-f_j^\tr Kb=f_j^\tr L=0.\qedhere
\]
\end{proof}

In particular, if $b(v_j)\ne0$, take $z_j$ to be the unit column
at $v_j$. The $k$ selected columns of $G$ can themselves be viewed
as a matrix $b$ for $k$ artificial inputs with entries $-1$ at
$v_1,\ldots,v_k$. By Lemma~\ref{local} they satisfy
$\mathcal R_k$ for these new inputs. We can therefore apply
Lemma~\ref{one} to the selected inverse columns whenever $k\ge3s+4$.

\section{Simultaneous ranks for distinct twists}\label{joint}

For $\tau\in\HH^*$ choose edge signs $\sigma(e)$ on $H$ with
\[
               \prod_{e\in W}\sigma(e)=(-1)^{\tau([W])}
\]
on every closed walk $W$, counting occurrences. To obtain the signs,
extend the binary functional on the cycle space to the entire edge
space and take $-1$ to the power of each edge value. Multiplication
by vertex signs at the two ends of every edge does not change any
closed-walk product. In particular, we may make all signs positive on
a prescribed forest by working outward from a root in each tree.

A \emph{twist} multiplies the two entries of $K$ on each edge by
its sign. For twists corresponding to distinct functionals use
subscripts $i$ on $\sigma,K,G,L,b$. All these matrices use the same
variables and base orientation. The input entries may have different
signs for different twists and are independent of the interior
variables. The single-matrix ranks are unchanged, since sign changes
of independent variables are field automorphisms and each input
column may be rescaled.

\begin{proposition}\label{many}
For all integers $m\ge1$ and $s\ge0$ there is an integer $a(m,s)$
with the following property. Given twists representing pairwise distinct functionals
$\tau_1,\ldots,\tau_m$ in $\HH^*$, assume
$\mathcal R_{a(m,s)}(Y)$. For any subspace $D_0\subseteq\FF^Y$
of dimension at most $s$, the rows
\[
               b_i(w),\qquad 1\le i\le m,\quad w\in\st(v),
\]
have rank $3m$ modulo $D_0$ at all but boundedly many vertices $v$,
uniformly in $D_0$.
\end{proposition}

\begin{proof}
Away from the input attachments and degree deficits, the conclusion
means that each star has rank three and the $m$ spans form a direct
sum in the quotient. We induct on $m$.
Lemma~\ref{one} gives $a(1,s)=3s+4$. For $m\ge2$ take
\[
 t=4m(s+2),\qquad s'=m(3t+4),\qquad a(m,s)=a(m-1,s').
\]
Thus the assertion holds for any $m-1$ of the twists and any
quotient by a subspace of dimension at most $s'$. The induction step
has two stages. We first prove independence of the $m$ center rows
outside a bounded set, modulo any subspace of dimension at most $t$. We then use this stronger
allowance for the quotient to handle whole stars modulo $D_0$.

\subsection*{A common calculation for the two stages}

Suppose a stage fails. On a subsequence choose for each graph a single
subspace $D$ in the allowed dimension range for which the number of
failing vertices tends to infinity. Choose distant failing vertices $v_1,\ldots,v_k$ far from
all input attachments and degree deficits and from the exceptional
sets for all $m-1$ twists modulo $D$. The parameters and sets of rows are as follows.
\[
\begin{array}{c|c|c|c}
 \text{stage}& \dim D\text{ at most} & k & S_j\\ \hline
 \text{centers}& t &3t+4 & \{v_j\}\\
 \text{stars}& s &s+2 &\st(v_j).
\end{array}
\]
For each $j$ there is a relation modulo $D$ among the twists on
$S_j$. In the star case use the center and two neighbors for each
twist, thereby removing the known relation \eqref{harm}. Every proper
subfamily of twists has independent spans there by induction. Hence
we can choose columns $z_{ij}$ supported on $S_j$ such that
\begin{equation}\label{relations}
 \sum_{i=1}^m z_{ij}^\tr b_i\in D,\qquad
                     z_{ij}^\tr b_i\notin D\quad\text{for every }i .
\end{equation}
In the center case normalize $z_{1j}$ to the unit column at $v_j$.

Let $Z_i$ have columns $z_{ij}$ and stack the left sides in
$B_0=\sum_i Z_i^\tr b_i$, a $k$-by-$|Y|$ matrix. Its row rank is at
most $\dim D$. Choose a full row rank $q$-by-$k$ matrix $T$ with
kernel the column space of $B_0$. We have
\[
             TB_0=0,\qquad q=k-\rk B_0\ge k-\dim D .
\]
This ordinary matrix identity will let us differentiate the relations
even when $D$ depends on the variables.

Let $U$ be the span in $\FF^Y$ of the rows of all $b_i$ at the
vertices of $\bigcup_j S_j$. Its dimension is at most $mk=s'$ for
centers and at most $4mk=t$ for stars. Bars below mean reduction
modulo $U$. Put
\[
       P_i=G_i Z_iT^\tr,\qquad
       p_i(v)=P_i^\tr\one_{\{v\}}\in\FF^q .
\]
Thus $p_i(v)$ is row $v$ of $P_i$ written as a column.
Differentiate $TB_0=0$ in the variable on an edge $uv$ of $R$,
and then take the quotient of each row by $U$. The rows of
$(\partial T)B_0$ belong to $U$, as do the rows of
$T(\partial Z_i)^\tr b_i$ because the supports of the columns of
$Z_i$ are fixed. For the remaining terms use
\[
 \partial b_i=-G_i(\partial K_i)b_i,\qquad
 TZ_i^\tr\partial b_i=P_i^\tr(\partial K_i)b_i,
\]
where the second equality uses $G_i^\tr=-G_i$.
Removing the common sign of the base orientation gives
\begin{equation}\label{edge}
 \sum_{i=1}^m \sigma_i(uv)
       \bigl(p_i(u)\bar b_i(v)-p_i(v)\bar b_i(u)\bigr)=0 .
\end{equation}
Here a column times a row means the list of $q$ multiples of that
row in the quotient. We may apply any linear functional on $\FF^q$
to the columns in this identity.

\subsection*{What the edge equations force}

Use induction again, now modulo $U$. Discard the bounded exceptional
sets for all choices of $m-1$ twists, the sets $S_j$, the input
attachments and vertices of degree below three. In local arguments we
stay at distance at least two from these sets, which still excludes
only boundedly many vertices. Thus any $m-1$ star spans form a direct
sum and each has rank three. In particular, for any $m-1$ twists
the two endpoint rows per twist on an edge are jointly independent.

On each such edge $uv$ the spaces
\[
                   \Span\{p_i(u),p_i(v)\}\subseteq\FF^q
\]
are the same for all $i$. Indeed any functional killing one pair in
\eqref{edge} kills all the others by independence of the remaining
endpoint rows. Call the dimension of this common space the
\emph{edge rank}. If it is two, apply functionals taking the values
$(1,0)$ and $(0,1)$ on $p_m(u),p_m(v)$ in \eqref{edge}. Both endpoint
rows for twist $m$ then belong to the sum of the other $m-1$ endpoint
planes.

At a vertex $v$ away from the sets $S_j$ we have
\begin{equation}\label{potential}
        \sum_{u\sim v} K_i(v,u)p_i(u)=0
\end{equation}
because $K_iP_i=Z_iT^\tr$. If one edge at $v$ has rank two, at
least one other does as well. Otherwise only one neighbor vector
for $i=1$ lies outside the line spanned by the nonzero $p_1(v)$,
contradicting \eqref{potential}.

Let $vu,vw$ be two such edges. For each $i<m$ the two endpoint
planes meet in the line through $\bar b_i(v)$, since the center and
two neighbors are independent. The sums of the planes over $i<m$
therefore intersect in the direct sum of these lines, by directness
of the star spans for $i<m$. The row $\bar b_m(v)$ lies in both
sums, giving
\begin{equation}\label{center}
                 \bar b_m(v)=\sum_{i<m}\lambda_i(v)\bar b_i(v).
\end{equation}
The coefficients are unique and all nonzero. A zero coefficient
would contradict independence for some $m-1$ twists. Thus one
incident edge of rank two forces a dependence of center rows.

\subsection*{Stage one. Independence of the centers}

Assume the center assertion fails and perform the calculation with
$k=3t+4$. By normalization, $G_1Z_1$ consists of the inverse columns
at $v_1,\ldots,v_k$. At these sites $b_1(v_j)\ne0$ by
\eqref{relations}. The consequence of Lemma~\ref{local} thus allows
us to apply Lemma~\ref{one} to $G_1Z_1$ modulo the kernel of $T$,
of dimension at most $t$ (identifying rows with their transposes).
The resulting star ranks are precisely those of $P_1$. Hence they
are three except at boundedly many vertices. By \eqref{potential}
the center and any neighbor then give independent vectors, so the
edge ranks are two and \eqref{center} holds outside a bounded set.

At a vertex $v$ where \eqref{center} holds at all its neighbors,
substitute these relations into \eqref{harm} for twist $m$.
The other $m-1$ star spans are independent, so for each $i<m$
\[
             \sum_{u\sim v}K_m(v,u)\lambda_i(u)\bar b_i(u)=0 .
\]
For twist $i$ the only relation on these neighbors is a multiple
of \eqref{harm}. Canceling the common base entries, we see that
$r(vu)\lambda_i(u)$ is independent of the neighbor $u$, where
$r=\sigma_m/\sigma_i$. Remove the bounded exceptional sets and their
neighbors so that all these identities hold on the large component.
For any two-step walk $u,v,w$ in it we obtain
\[
                    r(uv)r(vw)=\lambda_i(w)/\lambda_i(u).
\]
Multiplying along successive pairs of edges gives product one on
every even closed walk. But $r$ represents a nonzero functional,
since the twists are distinct, and the cycle classes in the large
component span $\HH$. Some closed walk thus has product $-1$ and must be odd.
Every odd closed walk has product $-1$, as one sees by joining it to
this walk by a path and returning by the same path. Therefore length
parity on the large component is given by the functional for $r$,
contrary to Proposition~\ref{parity}. Here we may fix the ratio
functional on a subsequence since $\HH^*$ is finite. This proves the center assertion
for every quotient by a subspace of dimension at most $t$.

\subsection*{Stage two. Independence of the stars}

Now suppose the star assertion fails. Use the calculation with
$k=s+2$ and $D=D_0$. Here $\dim U\le t$, so stage one applies
modulo $U$. Away from a bounded set the center rows are independent.
Consequently no remaining edge has rank two, by \eqref{center}.

On each remaining edge all the columns $p_i$ at both ends lie in
a single space of dimension at most one. If they all vanish at one
end, \eqref{edge} and independence of the center rows there imply
that they vanish at the other end too. Hence on the connected large
component left after these bounded deletions, either all columns
vanish or the same line contains all of them. Indeed a nonzero
column at a common vertex determines the line on every incident
edge. Thus $P_1$ restricted to the large component has rank at
most one.

By \eqref{relations} and Lemma~\ref{local}, the $k$ columns of
$G_1Z_1$ are independent on that component, which omits only
boundedly many rows. Hence $P_1=G_1Z_1T^\tr$ has rank
$q\ge k-s=2$ there. This contradiction completes the induction.
\end{proof}

\section{An alternating path and a character sum}\label{finish}

Choose two perfect matchings with different values of $h$ by
Lemma~\ref{classes}, and call the first one $M$. Their symmetric
difference is a disjoint union of $M$-alternating cycles, at least
one of which, say $C$, has nonzero binary homology. Its length tends
to infinity. Indeed, follow $C$ in a thin band, passing each vertex
on one side and crossing at most the third edge there. If $C$ is
one-sided, cross $C$ once in an edge interior to close up. This gives
a homotopic transverse curve, so $\rho(H)\le |E(C)|+1$.

Choose a fixed integer $p$, to be specified below, and a segment
$P=(v_1,\ldots,v_{2p})$ of $C$ with $v_{2j-1}v_{2j}\in M$.
Put $R=H-V(P)$. Then $M$ restricts to a perfect matching of $R$.
Make a private input leaf for each edge from $R$ to $P$ and call
the full input set $T$. We retain the variable of the original
edge on each input. The two edges of $C$ leaving $P$ at $v_1$
and $v_{2p}$ give \emph{end inputs} $x_L,x_R$. Partition the other
inputs into even and odd according to the index of the vertex on
$P$. Chords of $P$ need no input. We use only completions that
avoid those chords. Cubicity gives $|T|\le 2p+2$.

\begin{lemma}\label{inputs}
Given a fixed positive integer $a$, we can choose $p$ so that, on
a subsequence, one of the two sets of non-end inputs satisfies
$\mathcal R_a$.
\end{lemma}
\begin{proof}
Set $r=2a+1$ and take $2p>g(3r)$ from Lemma~\ref{small}.
We claim $\mathcal R_r(T)$. Otherwise, on some subsequence, there is
a set $X$ omitting only boundedly many vertices of $R$ with $d(X)<r$
for the full input set. Use $Z,I,U$ from Section~\ref{single}.
Here each missing incidence of $R$ corresponds to an input. No
island meets an input attachment, so $\Delta(I)=0$. Also, the only
vertices of $U$ that can meet an input are in $Z$, and every edge
of $R$ leaving $U$ starts in $Z$. By \eqref{count},
\[
 |\delta_H(U)|=\Delta(Z)+|\delta_R(U)|
      \le\Delta(Z)+e_R(Z,R\setminus(Z\cup I))\le 3d(X).
\]
Since $X\subseteq U$, the complement of $U$ in $H$ has bounded
order and contains $P$. After deleting $\delta_H(U)$, the component
containing $P$ is therefore in a disk and its boundary has size at
most $3r$. Lemma~\ref{small} bounds its order by $g(3r)$,
contradicting the choice of $p$.

If the even inputs satisfy $\mathcal R_a$, we are done. Otherwise
pass to a subsequence on which deleting a bounded set $S$ of rows
leaves their rank at most $a-1$. For any further bounded row set
$S'$, the rank on $T$ after deleting $S\cup S'$ is at least $r$
eventually. The end columns contribute at most two, so the odd
columns have rank at least $r-2-(a-1)=a$ even after those deletions.
In particular they have rank at least $a$ after deleting just $S'$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Put $m=|\HH^*|=|\HH|$ and take $a=a(m,m)$ in Lemma~\ref{inputs}.
Let $Y$ be the resulting set of inputs. If its inputs meet even-indexed vertices
of $P$, take $x=x_L$. Otherwise take $x=x_R$. For each $y\in Y$ the two positions
of $x,y$ on $P$ are an odd position followed by an even one. Deleting
those positions leaves only paths of even order. Thus any perfect matching
of $R$ with just the two leaves $x,y$ adjoined extends uniquely
by path edges to a perfect matching of $H$, as in Figure~\ref{pathfig}.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.07cm,y=1cm,font=\small,
  dot/.style={circle,fill=black,inner sep=1.75pt},
  chosen/.style={line width=2.05pt,line cap=round},
  plain/.style={line width=.48pt}]
\foreach \h in {0,-1.55}{
  \draw[plain] (-1,\h)--(8,\h);
  \draw[plain] (5,\h)--++(0,-.7);
  \foreach \i in {0,...,7}{
    \node[dot] at (\i,\h) {};
  }
  \foreach \i in {-1,8}{
    \draw[fill=white] (\i,\h) circle[radius=2.1pt];
  }
  \draw[fill=white] (5,\h-.7) circle[radius=2.1pt];
}
\foreach \i in {0,2,4,6}{\draw[chosen](\i,0)--++(1,0);}
\foreach \i in {1,3,6}{\draw[chosen](\i,-1.55)--++(1,0);}
\draw[chosen](-.93,-1.55)--(0,-1.55);
\draw[chosen](5,-1.55)--(5,-2.18);
\foreach \i in {1,...,8}{\node[above] at (\i-1,.04){$v_{\i}$};}
\node[above] at (-.5,.04){$x_L$};
\node[above] at (7.5,.04){$x_R$};
\node[right] at (5.06,-.39){$y$};
\node[right] at (5.06,-1.94){$y$};
\node[above] at (-.5,-1.49){$x$};
\node[left] at (-1.18,0){$M$};
\node[left] at (-1.18,-1.55){$N$};
\end{tikzpicture}
\caption{A completion for $p=4$, $x=x_L$ and $y$ at $v_6$.
Solid dots belong to $P$ and open dots indicate ends in $R$.
Heavy edges are matched. The pairs between $v_1$ and $v_6$ shift
by one place, while $v_7v_8$ stays matched. Only the relevant
contacts are shown.}\label{pathfig}
\end{figure}

Fix a base orientation and independent variables on $H$. Use all
$m$ twists with signs chosen positive along $P$, possible since it
is a path. For an edge set $S$ write $\sigma_i(S)=\prod_{e\in S}
\sigma_i(e)$. Denote the skew matrix on $R$ by $K_i$ and the input
block on $T$ by $L_i$. For an input $z$ on the edge $uv_j$ with
$u\in R$, the entry $L_i[u,z]$ is the original signed entry from
$u$ to $v_j$. Define
\[
         W_i=L_i^\tr K_i^{-1}L_i,\qquad b_i=-K_i^{-1}L_i .
\]
Here we use all input columns, restricting $b_i$ to $Y$ when applying
Proposition~\ref{many}. With leaves $x,y$ in that order and
$L'=L_i[R,\{x,y\}]$, skew block elimination gives
\begin{equation}\label{pfblock}
 \Pf\begin{pmatrix}K_i&L'\\ -(L')^\tr&0\end{pmatrix}
                 =\Pf(K_i) W_i[x,y].
\end{equation}
Indeed, multiplying on the right by the block unit upper triangular
matrix with off-diagonal block $-K_i^{-1}L'$, and on the left by
its transpose, makes the matrix block diagonal. The identity
$\Pf(S^\tr A S)=\det(S)\Pf(A)$ shows that this operation
preserves the Pfaffian, and the last block has Pfaffian $W_i[x,y]$.

\newpage
\noindent\emph{The character sum.} We claim the row identity
\begin{equation}\label{sum}
     \sum_{i=1}^m c_i W_i[x,Y]=0,\qquad
          c_i=\sigma_i(E(H))\Pf(K_i)\ne0 .
\end{equation}
To see this, fix $y\in Y$ and expand the Pfaffian in
\eqref{pfblock}. Every matching in the expansion uses both leaf
edges and completes along $P$ to a perfect matching $N$ of $H$.
Its base Pfaffian sign is independent of $i$. Since the completing
edges all have twist sign $+1$, the twist multiplier, including
$\sigma_i(E(H))$, is
\[
        \sigma_i(E(H))\sigma_i(N)
         =\sigma_i(E(H)\setminus N)=(-1)^{\tau_i(h(N))}.
\]
As $h(N)\ne0$, this sums to zero over $\tau_i\in\HH^*$. Indeed
adding any functional taking value one at $h(N)$ pairs opposite
terms. This proves \eqref{sum} monomial by monomial, including the
case of an empty expansion. The perfect matching of $R$ guarantees
that each $c_i$ is nonzero.

\par\medskip
\noindent\emph{A column of bounded support.} Let $D_0$ be the span of
the $m$ rows $W_i[x,Y]$. Differentiate
\eqref{sum} in the variable of an interior edge $uv$ and then
project the rows modulo $D_0$. The derivatives of the $c_i$ drop
out. Since $\partial W_i=b_i^\tr(\partial K_i)b_i$, removing the
common base sign yields
\[
 \sum_{i=1}^m c_i\sigma_i(uv)
     \bigl(b_i(u,x)\bar b_i(v,Y)-b_i(v,x)\bar b_i(u,Y)\bigr)=0 .
\]
Here $\bar b_i(v,Y)$ is row $v$ restricted to $Y$ and projected
modulo $D_0$. Since $\dim D_0\le m$, Proposition~\ref{many} gives
independence of the $2m$ endpoint rows on all but boundedly many
edges. Indeed, the star spans form a direct sum there and
\eqref{harm} is the only relation within each star up to scale.
Both scalar entries for each twist must vanish on every such
edge. The graph $R$ has a perfect matching and hence no isolated
vertices. Thus every column $b_i(\,\cdot\,,x)$ has bounded support.

\par\medskip
\noindent\emph{The alternating cycle forces unbounded support.}
Let $\xi$ be the neighbor of $x$ in $R$. List the path
$C-V(P)$ starting at $\xi=w_1$ as $w_1,\ldots,w_{2l}$. It has
$w_{2j-1}w_{2j}\in M$ and $l$ tends to infinity. For each $j$ the
graph $R-\{\xi,w_{2j}\}$ has a perfect matching. Use the edges
$w_{2i}w_{2i+1}$ for $1\le i<j$ inside the initial segment
and keep $M$ elsewhere. By the Pfaffian cofactor formula (equivalently, differentiate
$\det K_i=\Pf(K_i)^2$ in a formal skew entry before specialization),
\[
 (K_i^{-1})_{w_{2j},\xi}
   =\pm\frac{\Pf K_i[R\setminus\{\xi,w_{2j}\},R\setminus\{\xi,w_{2j}\}]}
                 {\Pf K_i}\ne0 ,
\]
since distinct matching monomials cannot cancel. The column
$b_i(\,\cdot\,,x)$ is a nonzero multiple of this inverse column,
so its support has size at least $l$. The contradiction proves
Theorem~\ref{main}.
\end{proof}

\end{document}